\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=29mm,right=29mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A counterexample to the commutant conjecture for operators without invariant subspaces},
  pdflang={en},
  pdfauthor={Daniel Kmita and Carlos Lizama},
  pdfsubject={Invariant subspaces and weakly closed operator algebras},
  pdfkeywords={Invariant subspaces, commutant, double commutant, quasinilpotent operators, weak operator topology}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\W}{\mathcal W}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\newcommand{\wot}{\mathrm{WOT}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ran}{ran}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\begin{document}
\begin{center}
{\LARGE\bfseries A counterexample to the commutant conjecture\\for operators without invariant subspaces\par}
\vspace{7pt}
{\large Daniel Kmita\textsuperscript{1} and Carlos Lizama\textsuperscript{2}\par}
\vspace{5pt}
{\small
\textsuperscript{1}Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Florian\'opolis, Brazil\\
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\\[2pt]
\textsuperscript{2}Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Santiago, Chile\\
Corresponding author: \href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}

\begin{abstract}
We disprove the commutant conjecture of Abramovich, Aliprantis, Sirotkin and Troitsky on both complex and real Hilbert spaces. We construct a quasinilpotent operator \(R\) such that \(T=R^2\) has no nontrivial closed invariant subspaces, yet \(R\) belongs to the double commutant of \(T\) and lies outside the weak operator closure of the polynomials in \(T\). For \(\norm{R}=1\), the best simultaneous approximation error on two orthonormal vectors can be made arbitrarily close to one. More generally, for every integer \(r\ge1\) we construct \(R\) whose positive powers are all transitive and have the same commutant. For every \(m\ge1\), the weakly closed unital algebra generated by \(R^m\) has codimension \(r-\lfloor r/m\rfloor\) in that generated by \(R\). We use \(\C[z]/(z^{r+1})\) to classify all weakly closed unital subalgebras of finite codimension in the latter algebra.
\end{abstract}

\section{Introduction}

Let \(T\) be a bounded operator on a complex Hilbert space \(H\). If \(T\) has no nontrivial closed invariant subspaces, then every nonzero vector \(u\) is cyclic. In particular, given an operator \(B\) commuting with \(T\), one can approximate \(Bu\) in norm by vectors \(p(T)u\), where \(p\) ranges over the complex polynomials. Can one choose the same polynomial for several vectors at once?

Write
\[
  \W(T)=\overline{\C[T]}^{\,\wot},\qquad
  \{T\}'=\{B\in\B(H):BT=TB\},\qquad \{T\}''=(\{T\}')',
\]
where \(\wot\) denotes the weak operator topology and all polynomial algebras contain the identity. Simultaneous norm approximation on every finite set of vectors is equivalent to membership in \(\W(T)\). Indeed, the weak and norm closures of the linear subspace
\[
      \{(p(T)u_1,\ldots,p(T)u_s):p\in\C[z]\}\subset H^s
\]
coincide. Abramovich, Aliprantis, Sirotkin and Troitsky \cite[Conjecture~16]{AAST} conjectured that \(\W(T)=\{T\}'\) whenever \(T\) has no nontrivial closed invariant subspaces. They posed the conjecture for both real and complex Banach spaces.

We show that simultaneous approximation can fail for two vectors even when \(B\in\{T\}''\). In our example \(B\) is a square root of \(T\). Polynomials in \(T\) can approximate \(B^3\) on every finite set of vectors, yet they cannot approximate the square root itself on one fixed pair.

Throughout, \(H\) is a separable infinite-dimensional complex Hilbert space. An operator is \emph{transitive} if every nonzero vector is cyclic over the given field. Such an operator is injective and has dense range, since its kernel and the closure of its range are invariant.

\begin{theorem}\label{thm:main}
There is a quasinilpotent operator \(R\in\B(H)\) such that \(T=R^2\) is transitive and
\begin{equation}\label{eq:main}
        R^3\in\W(T),\qquad R\in\{T\}''\setminus\W(T).
\end{equation}
Moreover,
\[
       \{T\}'=\{R\}',\qquad \W(R)=\W(T)\oplus\C R .
\]
There are \(e,x\in H\) and \(f,\psi\in H^*\) such that
\begin{equation}\label{eq:linear}
        f(p(R)e)+\psi(p(R)x)=p'(0) \qquad (p\in\C[z]).
\end{equation}
\end{theorem}

To see the role of the cube, take \(BT=TB\). Then \(B\) commutes with \(R^3\in\W(T)\) by separate WOT-continuity of multiplication. Thus
\[
                        R^2(BR-RB)=BR^3-R^3B=0.
\]
Injectivity gives \(BR=RB\). The WOT-continuous functional \(\Phi(A)=f(Ae)+\psi(Ax)\) in \eqref{eq:linear} vanishes on all polynomials in \(T\) and takes the value one at \(R\). Thus \(R\notin\W(T)\). In fact, for every \(p\in\C[z]\), Cauchy--Schwarz gives
\[
 \big(\norm{Re-p(T)e}^2+\norm{Rx-p(T)x}^2\big)^{1/2}
 \ge \big(\norm{f}^2+\norm{\psi}^2\big)^{-1/2}.
\]
Both terms in the separating functional are necessary. A functional \(A\mapsto g(Au)\) vanishing on all polynomials in \(T\) is zero by transitivity.

\subsection{Commutants and powers}

For every \(T\) one has
\[
                     \W(T)\subseteq\{T\}''\subseteq\{T\}' .
\]
Equality on the left is the double commutant property for the unital WOT-closed algebra \(\W(T)\). For background on this property for nonselfadjoint algebras see Marcoux and Mastnak \cite{MM}. In finite dimensions, cyclicity of \(T\) implies that every operator in its commutant is a polynomial in \(T\). Wogen \cite[\S0]{Wogen} discusses the distinctions between cyclicity, commutativity of the commutant and the equality \(\W(T)=\{T\}'\) in infinite dimensions. Theorem~\ref{thm:main} gives strict inclusion on the left even when \emph{every} nonzero vector is cyclic. The argument does not determine whether \(\{T\}'\) is commutative.

On the underlying real space \(H_{\R}\), let \(Ju=iu\). We write \(\W_{\R}(A)\) for the WOT-closure of the real polynomials in \(A\) and use a subscript \(\R\) for commutants in \(\B(H_{\R})\). We use the same symbol for a complex operator acting on \(H\) and on \(H_{\R}\).

\begin{theorem}\label{thm:all}
For each integer \(r\ge1\) there is a quasinilpotent, quasidiagonal operator \(R\in\B(H)\) such that, for every integer \(m\ge1\), the following assertions hold.
\begin{enumerate}
\item[\rm (i)] \(R^m\) is transitive on both \(H\) and \(H_{\R}\).
\item[\rm (ii)] \(\{R^m\}'=\{R\}'\) and \(\W(R)\subseteq\{R^m\}''\).
\item[\rm (iii)] With the direct sum taken over \(\C\),
\begin{equation}\label{eq:decomp}
 \W(R)=\W(R^m)\oplus
       \operatorname{span}_{\C}\{R^j:1\le j\le r,\ m\nmid j\}.
\end{equation}
The projections onto the two summands are WOT-continuous.
\item[\rm (iv)] \(J\in\{R^m\}''_{\R}\setminus\W_{\R}(R^m)\), whereas
\(JR^{r+1}\in\W_{\R}(R^m)\).
\end{enumerate}
\end{theorem}

It follows that
\begin{equation}\label{eq:dimension}
 \dim_{\C}\big(\{R^m\}''/\W(R^m)\big)
 \ \ge\ \dim_{\C}\big(\W(R)/\W(R^m)\big)
 \ =\ r-\lfloor r/m\rfloor .
\end{equation}
These are quotients of vector spaces. In particular, for \(m=2\) the lower bound on the left can be made arbitrarily large. The exact dimension in the middle counts the powers of degree at most \(r\) that are missing from the algebra of \(R^m\).

For each fixed \(m\ge2\), the difference \(r-\lfloor r/m\rfloor\) starts at one, tends to infinity and increases by at most one at each step. Thus every positive integer occurs as the codimension of \(\W(R^m)\) in \(\W(R)\). With \(\norm{R}=1\), the missing powers can be kept at distance arbitrarily close to one from \(\W(R^m)\), even when the error is measured on just two orthonormal vectors (Corollary~\ref{cor:distance}). The construction also determines all unital WOT-closed subalgebras of finite codimension in \(\W(R)\). By Theorem~\ref{cor:jet}, each of them contains \(\W(R^{r+1})\), so all are transitive and have the same commutant. Membership in any of them can be tested on the same pair of vectors.

The equality of commutants also relates our examples to the commuting chains studied by Szczepanski \cite[Definition~1.5]{Szczepanski}. In any such chain from \(R\) to a nonzero compact operator, one may replace \(R\) by \(R^m\) and conversely, since the next operator commutes with one if and only if it commutes with the other.

\subsection{Earlier constructions and proof outline}

On \(\ell^1\), Gallardo-Guti\'errez and Read \cite{GGR} constructed a quasinilpotent operator for which every nonconstant analytic germ gives a transitive operator. In \cite[Theorem~B]{KL} we constructed a transitive quasinilpotent \(Q\) on Hilbert space for which \(Q\) and \(Q^m\) generate the same norm-closed unital algebra for every \(m\ge1\). This gives codimension zero in the WOT setting. For each \(m\ge2\), Sendall \cite{Sendall} constructed a transitive quasinilpotent operator whose \(m\)th power has nontrivial invariant subspaces and a larger commutant. Here we separate the weakly closed algebras while keeping both the invariant subspaces and the commutant unchanged.

The construction starts from the coupled blocks introduced by Claude (Anthropic) \cite{Claude} for the invariant subspace problem on \(\ell^2\). For expositions of this method see Badea \cite{BadeaBlocks} and Tao \cite{Tao}. In \cite[Theorems A and B]{Badea}, Badea constructs quasinilpotent operators without nontrivial closed invariant subspaces on real and complex Hilbert spaces. His real example in Theorem B uses a complex structure \(J\) for which \(JA^2\) is a strong operator limit of real polynomials in \(A\). As Badea observed in \cite[Remark~4.5]{Badea}, it would suffice to exclude \(J\) from \(\W_{\R}(A)\) to obtain a real counterexample. Part~\textup{(iv)} with \(r=m=1\) gives this separation for the operator constructed here. Whether it holds for Badea's particular operator is a separate question.

Our construction imposes two conditions on the powers of \(R\). The first retains the coefficient of degree \(r\) in \(p(R)\) as a sum of two matrix coefficients. It then recovers every lower coefficient by multiplication by a power of \(R\). The second recovers \(R^a\) and \(iR^a\), for \(r+1\le a\le 2r+1\), as weak operator limits of real multiples of high powers. The exponents in those limits are eventually divisible by any prescribed positive integer. Related weak limits appear in Tomar \cite[Lemma~3.1 and Corollary~3.2]{Tomar}, who obtains nonzero WOT cluster points of normalized powers. Here we prescribe the limits needed to recover every power of degree greater than \(r\).

The difficulty lies in retaining a coefficient while the dimension of a cyclic nilpotent block increases. At a finite stage one may always write \(x=p(t)e\) and choose \(f\) to enforce the required identity. The functional that extracts a coefficient in the new cyclic basis can be far from the old functional extended by zero. In Lemma~\ref{lem:correction} we change \(p\) by a polynomial whose action on the embedded vector is small and whose action on the dual side cancels this discrepancy. The two extreme copies of the old block serve both to recover powers by compression and to propagate cyclicity. Section~\ref{sec:algebras} uses the recovered powers to prove the classification and describes the closed operators associated with simultaneous approximation.

\section{Recovering coefficients and powers}\label{sec:reduction}

Our inner products are linear in the first variable. The real inner product on \(H_{\R}\) is \(\re\ip{\cdot}{\cdot}\). Since
\[
        \ip{Au}{v}=\re\ip{Au}{v}+i\re\ip{Au}{iv},
\]
the real and complex weak operator topologies agree on \(\B(H)\). Moreover, \(\B(H)\) is WOT-closed in \(\B(H_{\R})\), as it is the real commutant of \(J\). Thus \(\W_{\R}(A)\subseteq\W(A)\) for every complex-linear \(A\). Over either field the WOT-closure of an algebra is an algebra by separate continuity of multiplication.

The construction in Sections~\ref{sec:block}--\ref{sec:trans} proves the following proposition. We first derive Theorems~\ref{thm:main} and~\ref{thm:all} from it.

\begin{proposition}\label{prop:construction}
Given an integer \(r\ge1\), there exist a transitive, quasinilpotent, quasidiagonal operator \(R\in\B(H)\), vectors \(e,x\in H\) and functionals \(f,\psi\in H^*\) such that
\begin{equation}\label{eq:moment}
       f(R^ke)+\psi(R^kx)=\delta_{kr}\qquad(k\ge0).
\end{equation}
There are also positive integers \(d_n\to\infty\), positive real numbers \(\eps_n\) and a periodic sequence \((a_n,c_n)\) taking every value in
\[
          \{r+1,\ldots,2r+1\}\times\{1,i\}
\]
such that each positive integer divides all sufficiently large \(d_n\) and
\begin{equation}\label{eq:recovery}
       \eps_n^{-1}R^{d_n}-c_n R^{a_n}\ \longrightarrow\ 0
                  \qquad\text{in the weak operator topology}.
\end{equation}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:all} from Proposition~\ref{prop:construction}]
Fix \(m\ge1\). For all large \(n\), the monomial \(\eps_n^{-1}R^{d_n}\) is a real polynomial in \(R^m\). Taking limits in \eqref{eq:recovery} along the indices for each pair \((a,c)\) gives \(R^a,iR^a\in\W_{\R}(R^m)\) for \(r+1\le a\le 2r+1\). Every integer \(k\ge 2r+2\) is the sum of \(r+1\) and a smaller integer at least \(r+1\). Induction gives
\begin{equation}\label{eq:tail}
                  \C R^k\subseteq\W_{\R}(R^m)\qquad(k\ge r+1).
\end{equation}

Let \(M\) be a nonzero closed real subspace invariant under \(R^m\). The set of real operators leaving \(M\) invariant is WOT-closed. For \(0\ne u\in M\), \eqref{eq:tail} gives
\[
           \operatorname{span}_{\C}\{R^j(R^{r+1}u):j\ge0\}\subseteq M.
\]
Since \(R\) is injective and transitive over \(\C\), the vector \(R^{r+1}u\) is nonzero and cyclic for \(R\). Thus \(M=H_{\R}\), proving \textup{(i)}.

If \(B\in\{R^m\}'_{\R}\), then \(B\) commutes with \(R^{r+1}\), \(R^{r+2}\) and \(JR^{r+1}\). Consequently,
\[
              R^{r+1}(BR-RB)=0,\qquad R^{r+1}(BJ-JB)=0 .
\]
By injectivity, \(B\) commutes with \(R\) and is complex-linear. Conversely every complex operator commuting with \(R\) commutes with \(R^m\) on \(H_{\R}\). This proves \textup{(ii)} and shows that \(J\in\{R^m\}''_{\R}\).

To determine the polynomial algebras, put
\begin{equation}\label{eq:phi}
 \Phi(A)=f(Ae)+\psi(Ax),\qquad
 \Phi_j(A)=\Phi(AR^{r-j})\qquad(0\le j\le r).
\end{equation}
These functionals are WOT-continuous. By \eqref{eq:moment},
\begin{equation}\label{eq:coeff}
            \Phi_j(p(R))=[z^j]p,\qquad p\in\C[z],
\end{equation}
where \([z^j]p\) denotes the coefficient of \(z^j\) in \(p\). In particular, if \(E_m=\{1\le j\le r:m\nmid j\}\), the functionals indexed by \(E_m\) vanish on \(\W(R^m)\). For each \(A\in\W(R)\) choose a net \(p_\lambda(R)\to A\) in WOT. By \eqref{eq:tail} and \eqref{eq:coeff} every operator
\[
                 p_\lambda(R)-\sum_{j\in E_m}\Phi_j(p_\lambda(R))R^j
\]
belongs to \(\W(R^m)\). Its limit is \(A-\sum_{j\in E_m}\Phi_j(A)R^j\). As \(\Phi_j(R^k)=\delta_{jk}\) for \(0\le j,k\le r\), this proves the direct sum and the assertion about its projections.

Finally, the real WOT-continuous functional
\[
              A\longmapsto \im\big(f(AR^re)+\psi(AR^rx)\big)
                 \qquad (A\in\B(H_{\R}))
\]
restricts to \(\im\Phi_0\) on the complex operators. By \eqref{eq:coeff} it vanishes on real polynomials in \(R^m\) and takes the value one at \(J\). This proves \textup{(iv)} in view of \eqref{eq:tail}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:construction}]
Take \(r=1\) and \(m=2\) in the preceding proof. Equation~\eqref{eq:tail} gives \(R^3\in\W(R^2)\), and \eqref{eq:coeff} with \(j=1\) gives \eqref{eq:linear}. The remaining assertions follow from \eqref{eq:decomp} and Theorem~\ref{thm:all}\textup{(i)--(ii)}.
\end{proof}

\section{Coupling cyclic nilpotents}\label{sec:block}

Fix an integer \(r\ge1\) for the remainder of the construction and put \(L=4r+2\). Let \(K\) be a complex Hilbert space of dimension \(d\ge L\), let \(t\) be a cyclic nilpotent on \(K\) and let \(e\) be a unit cyclic vector. Thus \(t^d=0\) and the vectors \(t^ke\), \(0\le k<d\), form a basis. Write \(\tau_j(t^ke)=\delta_{jk}\) for its coordinate functionals.

At this step we fix \(r+1\le a\le2r+1\) and \(c\in\{1,i\}\). We adapt the multiplier and coupling arguments of \cite[Lemmas~3.1 and 3.2]{Claude}. The two extreme multipliers must be distinct to separate the two copies of \(K\), and their mean must equal \(c\) to obtain the compression in \eqref{eq:compression}. We take
\[
                              u=c/2,\qquad v=3c/2 .
\]

\begin{lemma}\label{lem:mult}
For each \(\kappa>0\) and each positive integer \(b_0\) there are a multiple \(D\ge2d+1\) of \(b_0\) and complex numbers \(u_0,\ldots,u_{D-1}\) such that
\begin{gather}
   u_0=u,\qquad u_{D-1}=v,\qquad |u_j|\le\kappa\quad(0<j<D-1),\label{eq:mult}\\
                         \prod_{j=0}^{D-1}(1-u_jz)\equiv1\pmod{z^d}.\label{eq:prod}
\end{gather}
\end{lemma}

\begin{proof}
For a positive integer \(\nu\), take the Taylor polynomial \(P_\nu\) of degree at most \(d-1\) at zero of the analytic germ
\[
                        \big((1-uz)(1-vz)\big)^{-1/\nu}
\]
with value one at zero. By writing the germ as an exponential we see that every nonconstant coefficient of \(P_\nu\) tends to zero as \(\nu\to\infty\). Since \(d\) is fixed, \(P_\nu\to1\) uniformly on \(|z|\le1/\kappa\). For large \(\nu\), every factor \(1-\lambda z\) in its factorization has \(|\lambda|<\kappa\). Insert \(\nu\) copies of these factors between \(1-uz\) and \(1-vz\). The product is congruent to one modulo \(z^d\) by the definition of \(P_\nu\). Inserting further factors with multiplier zero gives the required size and divisibility.
\end{proof}

Put \(\ell=D-1\) and \(K'=K^D=\C^D\otimes K\). We index the copies of \(K\) from \(0\) to \(\ell\), with coordinate maps \(\pi_j:K'\to K\). Let \((\xi_j)_{j=0}^{\ell}\) be the standard basis of \(\C^D\), let \(E_{ij}\) be the corresponding matrix units and set \(E_j=E_{jj}\). Denote by \(U\) the shift \(U\xi_j=\xi_{j+1}\) for \(j<\ell\), \(U\xi_\ell=0\). We embed \(K\) in \(K'\) by the isometry
\begin{equation}\label{eq:embed}
             hy=\frac{\xi_0+\xi_\ell}{\sqrt2}\otimes y,\qquad
             h^*=\frac{\pi_0+\pi_\ell}{\sqrt2}.
\end{equation}
For \(\delta>0\) set
\begin{equation}\label{eq:XYZ}
 \begin{aligned}
   X&=I_D\otimes t,\\
   Y&=\diag(u_0,\ldots,u_\ell)\otimes t^a+\delta U\otimes I_K,\\
   Z&=(uE_0+vE_\ell)\otimes t^a .
 \end{aligned}
\end{equation}
Then \(XY=YX\), \(Xh=ht\), and
\begin{equation}\label{eq:compression}
          \norm{Y-Z}\le\kappa\norm{t^a}+\delta,\qquad h^*Yh=ct^a .
\end{equation}
Indeed, \(D\ge3\) makes the compression of \(U\otimes I_K\) zero.

\begin{lemma}\label{lem:block}
For each \(\eps>0\) there is a cyclic nilpotent \(S=S_\eps\) on \(K'\) with cyclic vector \(e'=he\) such that
\begin{equation}\label{eq:root}
               S^d=\eps Y,\qquad \lim_{\eps\downarrow0}\norm{S-X}=0
\end{equation}
with all other parameters fixed. If \(\tau'_r\) denotes the coordinate functional of degree \(r\) in the basis \((S^ke')_{0\le k<dD}\), then
\begin{equation}\label{eq:tau}
       \tau'_r=\sqrt2\,\tau_r\pi_0,\qquad
       h^*S^{dD-1}e'=\tfrac12(\eps\delta)^{D-1}t^{d-1}e .
\end{equation}
\end{lemma}

\begin{proof}
For \(0\le j<D\), the factor \(Y-u_jX^a\) sends vectors supported in copies \(j,\ldots,\ell\) to vectors supported in copies \(j+1,\ldots,\ell\). These factors commute, so their product is zero. In the expansion, the coefficient of \(Y^{D-k}X^{ak}\) vanishes for \(1\le k<d\) by \eqref{eq:prod}, and \(X^{ak}=0\) for \(k\ge d\). Therefore \(Y^D=0\).

Consider
\begin{equation}\label{eq:basis}
                 g_{ij}=X^iY^je',\qquad 0\le i<d,\quad 0\le j<D.
\end{equation}
For \(V_i=\operatorname{span}\{t^ke:i\le k<d\}\), set \(V_d=\{0\}\). The vectors with first index \(i\) belong to \(V_i^D\). In \(V_i^D/V_{i+1}^D\), identifying the class of \(t^ie\) with \(1\) in each copy, their images are
\[
                 \frac{\delta^j}{\sqrt2}U^j(\xi_0+\xi_\ell)
                         \qquad(0\le j<D).
\]
Indeed, every term containing \(t^a\) disappears in this quotient. The displayed vectors form a basis of \(\C^D\). Applying this successively to the quotients proves that \eqref{eq:basis} is a basis of \(K'\).

With \(g_{0,D}=0\), define
\[
 Sg_{ij}=
 \begin{cases}
             g_{i+1,j},&0\le i<d-1,\\
             \eps g_{0,j+1},&i=d-1 .
 \end{cases}
\]
Ordering the vectors by \(dj+i\) gives one nilpotent block with
\begin{equation}\label{eq:orbit}
                   S^{dj+i}e'=\eps^jg_{ij}.
\end{equation}
Since \(Yg_{ij}=g_{i,j+1}\) for \(j<\ell\) and \(Yg_{i,\ell}=0\), we obtain \(S^d=\eps Y\). In this fixed basis the only changes from \(X\) occur at \(i=d-1\), where \(Xg_{d-1,j}=0\). This proves norm convergence in \eqref{eq:root}.

The first coordinate of \(g_{ij}\) is \(\pi_0g_{ij}=u^jt^{i+aj}e/\sqrt2\). As \(a>r\), applying \(\sqrt2\,\tau_r\pi_0\) to \eqref{eq:orbit} gives zero except when \(j=0\) and \(i=r\), when it gives one. Finally, multiplying \(Y^{D-1}\) by \(X^{d-1}\) kills every term containing a diagonal factor of \(Y\). Hence
\[
        X^{d-1}Y^{D-1}=\delta^{D-1}E_{\ell0}\otimes t^{d-1}.
\]
Apply this formula to \(he\), multiply by \(\eps^{D-1}\) and apply \(h^*\) to obtain the second identity in \eqref{eq:tau}.
\end{proof}

\section{A correction preserving the moment identities}\label{sec:correction}

In addition to \(K,t,e\), suppose that we are given \(p\in\C[z]\) and \(\psi\in K^*\) satisfying
\begin{equation}\label{eq:nonzero}
                         \psi(t^{d-1}e)\ne0 .
\end{equation}
Set
\begin{equation}\label{eq:data}
                    x=p(t)e,\qquad f=\tau_r-\psi p(t).
\end{equation}
Here \(\psi p(t)\) denotes the functional \(y\mapsto\psi(p(t)y)\). Since \(p(t)\) commutes with \(t\),
\begin{equation}\label{eq:finite}
                  f(t^ke)+\psi(t^kx)=\delta_{kr}\quad(k\ge0).
\end{equation}
For \(k\ge d\) both terms vanish. At the next stage set \(\psi'=\psi h^*\). By \eqref{eq:tau}, \(\psi'(S^{dD-1}e')\ne0\), so \eqref{eq:nonzero} persists.

We want \(x'\) close to \(hx\) and \(f'\) close to \(fh^*\). Keeping \(p\) unchanged would give \(p(S)e'\to hx\) as \(\eps\downarrow0\), but would leave the error
\begin{equation}\label{eq:error}
               \tau'_r-\tau_rh^*=\frac{1}{\sqrt2}\tau_r(\pi_0-\pi_\ell)
\end{equation}
in the functional. We correct this error by an operator that vanishes on the embedded copy of \(K\) in the limit.

\begin{lemma}\label{lem:correction}
Fix \(D\) and the multipliers from Lemma~\ref{lem:mult}. Given \(\theta>0\), for every sufficiently small \(\delta>0\) and then every sufficiently small \(\eps>0\), there is \(p_{\rm new}\in\C[z]\) such that
\begin{align}
    x'&=p_{\rm new}(S)e', & f'&=\tau'_r-\psi'p_{\rm new}(S),\label{eq:new}\\
    \norm{x'-hx}&<\theta, & \norm{f'-fh^*}&<\theta .\label{eq:closeness}
\end{align}
The identity \(f'(S^ke')+\psi'(S^kx')=\delta_{kr}\) holds for every \(k\ge0\).
\end{lemma}

\begin{proof}
Choose a polynomial \(B\) supported in degrees \(d-1-r,\ldots,d-1\) with
\begin{equation}\label{eq:B}
                            \psi B(t)=-\tau_r .
\end{equation}
To do this, evaluate \eqref{eq:B} successively on \(t^je\) for \(j=r,r-1,\ldots,0\). The coefficient of \(z^{d-1-j}\) is multiplied by \(\psi(t^{d-1}e)\ne0\). Higher powers vanish on \(t^je\) and the lower coefficients have already been chosen. For \(j>r\) both sides vanish. The inequalities \(d\ge4r+2\) and \(r+1\le a\le2r+1\) give \(d-1-r\ge a\) and \(d-1-r+a\ge d\). Thus
\begin{equation}\label{eq:kill}
                 B(z)=z^a b(z)\quad\text{and}\quad B(t)t^a=0
\end{equation}
for a polynomial \(b\).

For two commuting variables define
\begin{equation}\label{eq:C}
      C(s,y)=b(s)\frac{y-us^a}{v-u}-\delta^{1-D}B(s)y^{D-1}.
\end{equation}
We first compute \(C(X,Y)\). By \eqref{eq:kill}, the product \(B(X)Y^{D-1}\) loses every word in the expansion of \(Y^{D-1}\) that contains at least one diagonal factor. The remaining word gives
\[
                   B(X)Y^{D-1}=\delta^{D-1}E_{\ell0}\otimes B(t).
\]
Using \(b(t)t^a=B(t)\) in the first term of \eqref{eq:C} now yields
\begin{align}
 C(X,Y)&=C_0+\frac{\delta}{v-u}\,U\otimes b(t),\label{eq:C0}\\
 C_0&=\left(\diag\left(\frac{u_j-u}{v-u}\right)_{j=0}^{\ell}
                        -E_{\ell0}\right)\otimes B(t).\nonumber
\end{align}
The scalar diagonal entries at the two ends are \(0\) and \(1\). The term \(-E_{\ell0}\) subtracts the first input from the last. In particular,
\[
 C_0h=0,\qquad
 \pi_0C_0=0,\qquad
 \pi_\ell C_0=B(t)(\pi_\ell-\pi_0).
\]
It follows from \eqref{eq:B} and \eqref{eq:error} that
\begin{equation}\label{eq:dual}
   \psi'C_0=\frac1{\sqrt2}\psi B(t)(\pi_\ell-\pi_0)
           =\frac1{\sqrt2}\tau_r(\pi_0-\pi_\ell)=\tau'_r-\tau_rh^* .
\end{equation}
Since \(h^*p(X)=p(t)h^*\), these identities give precisely
\begin{equation}\label{eq:target}
           (p(X)+C_0)e'=hx,\qquad
           \tau'_r-\psi'(p(X)+C_0)=fh^* .
\end{equation}

It remains to realize \eqref{eq:target} up to the prescribed error by a polynomial in \(S\). Set
\begin{equation}\label{eq:newp}
                    p_{\rm new}(z)=p(z)+C(z,z^d/\eps).
\end{equation}
Let \(M=\max(1,\norm{\psi})\). First take \(\delta>0\) so small that the second term in \eqref{eq:C0} has norm less than \(\theta/(2M)\). With \(\delta\) fixed, \(C\) is a fixed polynomial and
\[
             p_{\rm new}(S)=p(S)+C(S,Y)\longrightarrow p(X)+C(X,Y)
                         \quad\text{as }\eps\downarrow0
\]
by \eqref{eq:root}. Take \(\eps\) so small that the norm of the difference is less than \(\theta/(2M)\). Now \eqref{eq:target}, \(\norm{e'}=1\) and \(\norm{\psi'}=\norm{\psi}\) give \eqref{eq:closeness}. The moment identity follows from \eqref{eq:new} exactly as in \eqref{eq:finite}.
\end{proof}

The order of the two small parameters in this proof is important. Although the coefficient \(\delta^{1-D}\) in \eqref{eq:C} may be large, it cancels exactly in the calculation at \((X,Y)\). After fixing \(\delta\), we use norm continuity at this pair. No bound on the coefficients of \(p_{\rm new}\) is required from one stage to the next.

\section{Polynomials acting on the extreme copies}\label{sec:extreme}

We next record two estimates for proving transitivity. One lets us choose the polynomial actions on the two extreme copies independently. The other supplies a positive matrix coefficient from the first copy to the last. We work with \(z^L\C[z]\) throughout this section so that all polynomials passed to the next stage are divisible by \(z^{2a}\) for any of the permitted choices of \(a\).

\begin{lemma}\label{lem:split}
Let \(\F\subset z^L\C[z]\) be finite and let \(\theta>0\). For sufficiently small \(\kappa>0\) in Lemma~\ref{lem:mult}, then sufficiently small \(\delta>0\) and finally sufficiently small \(\eps>0\), one has
\begin{equation}\label{eq:old}
                 \norm{q(S)-I_D\otimes q(t)}<\theta\qquad(q\in\F).
\end{equation}
In addition, for every pair \(q_-,q_+\in\F\) there is a polynomial \(Q\in z^L\C[z]\) with
\begin{equation}\label{eq:split}
             \norm{Q(S)-E_0\otimes q_-(t)-E_\ell\otimes q_+(t)}<\theta .
\end{equation}
\end{lemma}

\begin{proof}
Write \(q_\pm(z)=z^{2a}p_\pm(z)\), which is possible since \(L\ge2a\). Put
\[
  G(s,y)=p_-(s)\frac{y^2-vs^ay}{u(u-v)}
          +p_+(s)\frac{y^2-us^ay}{v(v-u)}.
\]
At \(y=us^a\) this gives \(q_-(s)\), at \(y=vs^a\) it gives \(q_+(s)\), and at \(y=0\) it vanishes. Thus
\[
                   G(X,Z)=E_0\otimes q_-(t)+E_\ell\otimes q_+(t).
\]
Taking \(Q(z)=G(z,z^d/\eps)\) gives \(Q(S)=G(S,Y)\) and \(Q\in z^L\C[z]\), since each monomial of \(G\) contains \(y\) and \(d\ge L\).

For clarity, fix \(M>1+\max(\norm{t},(3/2)\norm{t^a})\) before choosing \(D\). If all four operator norms are at most \(M\), telescoping each monomial gives
\[
 \norm{G(S,Y)-G(X,Z)}
             \le C_G\big(\norm{S-X}+\norm{Y-Z}\big),
\]
where \(C_G\) depends only on \(M\) and the coefficients and degrees of \(G\). The finitely many \(G\)'s are independent of \(D,\delta,\eps\). By \eqref{eq:compression} we can make \(\norm{Y-Z}\) sufficiently small by first restricting \(\kappa\) and then \(\delta\). With \(D\), the multipliers and \(\delta\) now fixed, \eqref{eq:root} makes \(\norm{S-X}\) sufficiently small for all pairs. This last convergence need not be uniform in \(D\). This also gives \eqref{eq:old} since \(q(X)=I_D\otimes q(t)\).
\end{proof}

\begin{lemma}\label{lem:reach}
For the fixed operator \(S\) of Lemma~\ref{lem:block} there are \(\mu>0\) and a finite set \(\mathcal P\subset z^L\C[z]\) such that \(\norm{q(S)}\le1\) for each \(q\in\mathcal P\) and
\begin{equation}\label{eq:reach}
          \max_{q\in\mathcal P}\re\ip{q(S)y}{w}\ge\mu
\end{equation}
whenever \(y,w\in K'\) satisfy
\begin{equation}\label{eq:pairs}
 \norm{y},\norm{w}\le2,\qquad \norm{\pi_0y}\ge1/4,\qquad
                                     \norm{\pi_\ell w}\ge1/4 .
\end{equation}
\end{lemma}

\begin{proof}
Since \(S^{d^2}=\eps^dY^d\) and \(\pi_0Y^d=u^dt^{ad}\pi_0=0\), the first coordinate of every vector in \(\ran S^{d^2}\) is zero. On the last copy, \(Y\) acts as \(vt^a\), so \(S^{d^2}\) kills that copy. The operator \(S\) consists of a single nilpotent block of size \(dD\). Hence
\begin{equation}\label{eq:last}
             \xi_\ell\otimes K\subseteq\ker S^{d^2}=\ran S^{dD-d^2}.
\end{equation}

If \(\pi_0y\ne0\), the first nonzero coordinate of \(y\) in the basis of powers of \(S\) applied to \(e'\) has index \(j_0<d^2\). Write \(y=S^{j_0}P(S)e'\) with \(P(0)\ne0\). The inverse of \(P(S)\) is a polynomial in \(S\) by nilpotence. Thus
\[
                 \{q(S)y:q\in z^L\C[z]\}=\ran S^{j_0+L}.
\]
Since \(D\ge2d+1\) and \(d\ge L\), we have \(dD-d^2\ge d^2+L\). By \eqref{eq:last} the displayed range contains the whole last copy. Choose \(q\) taking \(y\) to \(\xi_\ell\otimes\pi_\ell w\). Then \(\re\ip{q(S)y}{w}=\norm{\pi_\ell w}^2>0\), and positivity persists after division by \(\norm{q(S)}\). The pairs in \eqref{eq:pairs} form a compact set. A finite subcover by the open sets of strict positivity gives \(\mathcal P\), and the maximum in \eqref{eq:reach} has a positive minimum on this compact set.
\end{proof}

\section{The limit operator}\label{sec:limit}

\subsection{The induction}

Choose a periodic sequence \((a_n,c_n)_{n\ge0}\) as in Proposition~\ref{prop:construction}. At stage \(n\) we have a Hilbert space \(K_n\) of dimension \(d_n\), a cyclic nilpotent \(t_n\) with unit cyclic vector \(e_n\), data \(p_n,\psi_n,x_n,f_n\) satisfying \eqref{eq:nonzero}--\eqref{eq:finite}, and a finite set \(\F_n\subset z^L\C[z]\) containing zero. For \(n\ge1\) we also have a constant \(\mu_n>0\) from Lemma~\ref{lem:reach}.

Start with \(K_0=\C^L\), let \(t_0\) be the forward nilpotent shift and take \(e_0\) to be the first standard basis vector. Let \(\psi_0\) be the last coordinate functional, \(p_0=0\) and \(\F_0=\{0\}\). Having completed stage \(n\), set
\begin{equation}\label{eq:theta}
               \theta_{n+1}=2^{-n-6}\min\{1,\mu_1,\ldots,\mu_n\},
\end{equation}
where the minimum is \(1\) for \(n=0\). We shall use
\begin{equation}\label{eq:tailsize}
        \eta_n=\sum_{j>n}\theta_j,\qquad \eta_0<1,\qquad
                      \eta_n\le\mu_n/4\quad(n\ge1).
\end{equation}

Apply the preceding lemmas with \(t=t_n\), \(a=a_n\), \(c=c_n\), \(\F=\F_n\) and \(\theta=\theta_{n+1}\). Take \(b_0=n+2\) in Lemma~\ref{lem:mult}, so that \(n+2\mid D_n\). Let
\[
     K_{n+1}=K_n^{D_n},\qquad d_{n+1}=d_nD_n,\qquad
     X_n=I_{D_n}\otimes t_n.
\]
Identify \(K_n\) with its image under \(h_n\) from \eqref{eq:embed}. Denote the other two operators in \eqref{eq:XYZ} by \(Y_n,Z_n\). We choose the parameters so that \(\norm{Y_n-Z_n}\le1\) and \eqref{eq:closeness}, \eqref{eq:old} and \eqref{eq:split} hold with tolerance \(\theta_{n+1}\). Indeed Lemma~\ref{lem:split} first allows us to choose \(\kappa\) before the multipliers and their number are known. Once they have been chosen, Lemmas~\ref{lem:correction} and \ref{lem:split} both allow all sufficiently small \(\delta>0\), followed by all sufficiently small \(\eps>0\).

Write \(t_{n+1}=S_{\eps_n}\). In the final choice of \(\eps_n\) impose the additional estimates
\begin{align}
 \norm{t_{n+1}-X_n}&<\theta_{n+1},\label{eq:closeT}\\
 \norm{t_{n+1}^{d_i}-X_n^{d_i}}
              &<2^{-(n-i+1)}\,2^{-i d_i}\qquad(0\le i\le n).\label{eq:small}
\end{align}
These are finitely many conditions at a fixed stage, possible by \eqref{eq:root}. Set \(e_{n+1}=h_ne_n\), \(\psi_{n+1}=\psi_nh_n^*\) and take \(p_{n+1},x_{n+1},f_{n+1}\) from Lemma~\ref{lem:correction}. Equation~\eqref{eq:tau} gives \(\psi_{n+1}(t_{n+1}^{d_{n+1}-1}e_{n+1})\ne0\), which is the nonvanishing condition for the next step.

Apply Lemma~\ref{lem:reach} to \(t_{n+1}\) to obtain \(\mathcal P_{n+1}\) and \(\mu_{n+1}\). Define \(\F_{n+1}\) to be the union of \(\F_n\), \(\mathcal P_{n+1}\), the polynomials \(Q\) from \eqref{eq:split} for all pairs in \(\F_n\), and the single monomial
\begin{equation}\label{eq:monomial}
                         b_n(z)=\eps_n^{-1}z^{d_n}.
\end{equation}
All these polynomials lie in \(z^L\C[z]\). In particular,
\begin{equation}\label{eq:bcompress}
            b_n(t_{n+1})=Y_n,\qquad
            h_n^*b_n(t_{n+1})h_n=c_nt_n^{a_n}.
\end{equation}
Including \(b_n\) in every subsequent family will control its evaluation at the limit operator, even though \(\eps_n^{-1}\) can be arbitrarily large.

\subsection{Uniform bounds and convergence}

By \eqref{eq:closeT} we have \(\norm{t_n}\le1+\eta_0<2\). Thus
\[
             \norm{Y_n}\le 1+\norm{Z_n}
                         \le 1+\tfrac32\,2^{2r+1}=:C_* .
\]
The norm of the direct sum in \eqref{eq:split} is the maximum of the two old norms. The polynomials in \(\mathcal P_{n+1}\) have norm at most one at \(t_{n+1}\). Together with \eqref{eq:old} and \eqref{eq:bcompress}, induction gives
\begin{equation}\label{eq:uniform}
        \max_{q\in\F_n}\norm{q(t_n)}
          \le C_*+\sum_{j=1}^n\theta_j<C_*+1=:C_1 .
\end{equation}

Let \(H\) be the completion of the increasing union of the \(K_n\). This is a separable infinite-dimensional complex Hilbert space, so unitary equivalence gives the construction on any such space. Denote the orthogonal projection onto \(K_n\) by \(P_n\). Since \(X_n h_n=h_nt_n\), \eqref{eq:closeT} gives
\[
         \norm{t_{n+1}h_ny-h_nt_ny}\le\theta_{n+1}\norm y
                          \qquad(y\in K_n).
\]
For \(y\) in the union, the sequence \((t_nP_ny)\) is therefore Cauchy. Uniform boundedness gives strong convergence of \(t_nP_n\) on \(H\) to an operator \(R\). For any fixed polynomial \(q\) we also have
\begin{equation}\label{eq:sot}
                         q(t_n)P_n\longrightarrow q(R)
                         \qquad\text{strongly}.
\end{equation}
Indeed \(P_n\to I\) strongly and products of uniformly bounded strongly convergent sequences converge strongly.

Fix \(i\ge0\). Starting with \(t_i^{d_i}=0\), use \(\norm{X_n^{d_i}}=\norm{t_n^{d_i}}\) and sum \eqref{eq:small} over the steps \(n\ge i\). By \eqref{eq:sot},
\[
            \norm{R^{d_i}}\le\sum_{n=i}^\infty
                   2^{-(n-i+1)}\,2^{-i d_i}=2^{-i d_i}.
\]
The spectral radius formula gives \(\sigma(R)=\{0\}\).

The same projections witness quasidiagonality. Indeed \(X_n^*h_n=h_nt_n^*\), so the argument proving strong convergence of \(t_nP_n\) also gives strong convergence of \(t_n^*P_n\), necessarily to \(R^*\). Summing \eqref{eq:closeT} on \(K_n\) for both sequences yields
\[
 \norm{(I-P_n)RP_n}\le\eta_n,\qquad
 \norm{(I-P_n)R^*P_n}\le\eta_n.
\]
Hence \(\norm{RP_n-P_nR}\le2\eta_n\to0\). The \(P_n\) have finite rank and increase strongly to the identity.

The vectors \(e_n\) represent one unit vector \(e\). By \eqref{eq:closeness} the vectors \(x_n\) converge in norm to some \(x\in H\). For the functionals, \(h_n^*P_{n+1}=P_n\) under the identifications of the spaces. It follows that
\[
       \norm{f_{n+1}P_{n+1}-f_nP_n}<\theta_{n+1},\qquad
                        \psi_{n+1}P_{n+1}=\psi_nP_n .
\]
Denote the norm limits by \(f,\psi\), respectively. For each fixed \(k\ge0\), \eqref{eq:sot} and norm convergence of \(x_n\) yield \(t_n^kx_n\to R^kx\). Passing to the limit in \eqref{eq:finite} proves \eqref{eq:moment}.

\subsection{Weak limits of high powers}

For \(q\in\F_n\) the inclusion \(q\in\F_j\) holds for all \(j\ge n\). Applying \eqref{eq:old} to each subsequent inclusion and using \eqref{eq:sot} and \eqref{eq:uniform}, we obtain
\begin{equation}\label{eq:transfer}
 \norm{q(R)}\le C_1,\qquad
 \norm{q(R)y-q(t_n)y}\le\eta_n\norm y\qquad(y\in K_n).
\end{equation}
Indeed, the difference at step \(j+1\) on a vector of \(K_j\) has norm at most \(\theta_{j+1}\) times the norm of that vector, because \(q(X_j)h_j=h_jq(t_j)\).

For \(b_n\) the estimate starts at stage \(n+1\). Applying it to \(h_ny\) and pairing with \(h_nw\), we obtain from \eqref{eq:bcompress}
\[
   \big|\ip{b_n(R)y}{w}-c_n\ip{t_n^{a_n}y}{w}\big|
             \le\eta_{n+1}\norm y\norm w\qquad(y,w\in K_n).
\]
For \(y,w\) in the union of the spaces, \eqref{eq:sot} applies to the finitely many possible exponents \(a_n\). Thus
\[
                \ip{(b_n(R)-c_nR^{a_n})y}{w}\longrightarrow0 .
\]
The uniform bound \(\norm{b_n(R)}\le C_1\) extends this convergence to every \(y,w\in H\), proving \eqref{eq:recovery}. Finally, \(n+2\mid D_n\) and \(d_{n+1}=d_nD_n\) imply that every positive integer divides all sufficiently large \(d_n\).

\section{Transitivity of the limit}\label{sec:trans}

We complete the proof of Proposition~\ref{prop:construction} by showing that every nonzero vector is cyclic for \(R\) over \(\C\). We use the averaging argument of the coupled-block construction \cite[\S5]{Claude}. Its purpose here is to retain the lower bound from a fixed finite stage as we approximate two arbitrary vectors at later stages.

For \(y,w\in K_j\) put
\[
            F_j(y,w)=\max_{q\in\F_j}\re\ip{q(t_j)y}{w}.
\]
This number is nonnegative since \(0\in\F_j\). For \(j\ge1\) let \(\ell_j=D_{j-1}-1\) and use the decomposition \(K_j=K_{j-1}^{D_{j-1}}\) to define
\[
      A_{j,-}=\sqrt2\,\pi_0,\qquad A_{j,+}=\sqrt2\,\pi_{\ell_j}
                     \quad\text{from }K_j\text{ to }K_{j-1}.
\]
Both maps are left inverses of \(h_{j-1}\) and
\begin{equation}\label{eq:mean}
                  \frac12\sum_{\sigma=\pm}\norm{A_{j,\sigma}y}^2
                              \le\norm y^2 .
\end{equation}
Choose a maximizing polynomial in \(F_{j-1}(A_{j,\sigma}y,A_{j,\sigma}w)\) separately for each sign. The polynomial \(Q\) obtained from this pair in \eqref{eq:split} belongs to \(\F_j\). Evaluating its matrix coefficient and accounting for the two factors of \(\sqrt2\) gives
\begin{equation}\label{eq:rec}
  F_j(y,w)\ge\frac12\sum_{\sigma=\pm}
        F_{j-1}(A_{j,\sigma}y,A_{j,\sigma}w)-\theta_j\norm y\norm w .
\end{equation}

Now fix unit vectors \(\xi,\zeta\in H\). Choose \(n\ge1\) so large that, with \(\alpha=P_{n-1}\xi\) and \(\beta=P_{n-1}\zeta\),
\[
             \norm{\xi-\alpha}<1/8,\qquad \norm{\zeta-\beta}<1/8 .
\]
For \(M\ge n\), start with \(y_M=P_M\xi\) and \(w_M=P_M\zeta\). Take independent uniform signs \(\sigma_j\), \(M\ge j>n\), and set, in descending order,
\[
           y_{j-1}=A_{j,\sigma_j}y_j,\qquad
           w_{j-1}=A_{j,\sigma_j}w_j.
\]
We use the same sign for the two vectors at each step. Conditional on the choices above level \(j\), inequality \eqref{eq:mean} bounds the expected squared norm at the next step by the current squared norm. Hence \(\E\norm{y_j}^2,\E\norm{w_j}^2\le1\). The maps fix \(\alpha\) and \(\beta\) under the identifications, so the same argument for the differences gives
\[
      \E\norm{y_n-\alpha}^2\le\norm{P_M(\xi-\alpha)}^2<1/64,\qquad
      \E\norm{w_n-\beta}^2<1/64 .
\]
By Markov's inequality and the union bound, with probability at least \(1/2\) both differences have norm less than \(1/4\). On this event \(\norm{y_n},\norm{w_n}\le2\). By the embedding of \(K_{n-1}\) into \(K_n\),
\[
    \norm{\pi_0y_n}\ge\frac{\norm\alpha}{\sqrt2}-\frac14>\frac14,\qquad
    \norm{\pi_{\ell_n}w_n}\ge\frac{\norm\beta}{\sqrt2}-\frac14>\frac14,
\]
since \(\norm\alpha,\norm\beta>7/8\). Lemma~\ref{lem:reach} gives \(F_n(y_n,w_n)\ge\mu_n\) on this event. On its complement we use \(F_n\ge0\).

Taking expectations in \eqref{eq:rec} and using Cauchy--Schwarz to bound \(\E(\norm{y_j}\norm{w_j})\) by one, we obtain
\begin{align*}
 F_M(P_M\xi,P_M\zeta)
    &\ge \E F_n(y_n,w_n)-\sum_{j=n+1}^M\theta_j\\
    &\ge \mu_n/2-\eta_n\ge\mu_n/4
\end{align*}
by \eqref{eq:tailsize}. For a maximizing \(q_M\in\F_M\), inequality \eqref{eq:transfer} gives
\[
    \re\ip{q_M(R)\xi}{\zeta}\ge
        \frac{\mu_n}{4}-\eta_M
        -C_1\big(\norm{\xi-P_M\xi}+\norm{\zeta-P_M\zeta}\big).
\]
Here \(n\) was fixed before \(M\), so the right side is positive for all sufficiently large \(M\). No unit vector \(\zeta\) is orthogonal to the cyclic subspace generated by \(\xi\). This proves transitivity and completes the proof of Proposition~\ref{prop:construction} and Theorems~\ref{thm:main} and~\ref{thm:all}.\hfill\(\square\)

\subsection*{Simultaneous approximation on an orthonormal pair}

On either vector separately the infimum of the approximation error is zero by transitivity. On the pair the best error can be arbitrarily close to the upper bound obtained by taking the zero polynomial.

\begin{corollary}\label{cor:distance}
For every integer \(r\ge1\) and \(0<\alpha<1\), there are a norm-one operator \(R\) satisfying Theorem~\ref{thm:all} and an orthonormal pair \(u,v\) such that
\[
  \inf_{A\in\W(R^m)}
       \max_{\xi\in\{u,v\}}\norm{(R^j-A)\xi}>1-\alpha
 \qquad (m\ge2,\ 1\le j\le r,\ m\nmid j).
\]
In particular, \(\operatorname{dist}(R^j,\W(R^m))>1-\alpha\) for all these \(m,j\).
\end{corollary}

\begin{proof}
Multiply the right side of \eqref{eq:theta} by a fixed \(0<\gamma\le1\). All the estimates remain valid, with \(\eta_0\le\gamma/32\). Write \(R_0\) for the resulting operator before normalization. At the initial stage \(x_0=0\) and \(\norm{f_0}=\norm{\psi_0}=1\), since \(t_0\) is the forward shift on \(\C^L\). Thus \eqref{eq:closeness} and \eqref{eq:closeT} give
\[
 \norm{x}\le\eta_0,\qquad \norm{f}\le1+\eta_0,\qquad
 \norm{\psi}=1,\qquad \norm{R_0}\le1+\eta_0.
\]
Set \(R=R_0/\norm{R_0}\). Positive rescaling preserves all assertions of Theorem~\ref{thm:all}. Take \(u=e\) and choose \(v\) so that \(u,v\) are orthonormal and \(x\in\operatorname{span}\{u,v\}\). For every \(B\in\B(H)\), put \(M(B)=\max\{\norm{Bu},\norm{Bv}\}\). Then \(\norm{Bx}\le\sqrt2\,\norm{x}M(B)\) by Cauchy--Schwarz.

Fix \(m,j\) as above. For \(A\in\W(R^m)=\W(R_0^m)\), the operator \(B=R^j-A\) commutes with \(R_0\). Using \eqref{eq:phi}--\eqref{eq:coeff} for \(R_0\) gives
\begin{align*}
 \norm{R_0}^{-j}=|\Phi_j(B)|
 &=|f(R_0^{r-j}Be)+\psi(R_0^{r-j}Bx)|\\
 &\le(1+3\eta_0)\norm{R_0}^{r-j} M(B).
\end{align*}
Thus \(M(B)\ge[(1+3\eta_0)(1+\eta_0)^r]^{-1}\). Choose \(\gamma\) so small that this lower bound exceeds \(1-\alpha\), independently of \(m,j\) and \(A\).
\end{proof}

\section{Algebras with the same commutant}\label{sec:algebras}

The coefficient functionals classify the unital complex subalgebras of \(\W(R)\) that are WOT-closed and have finite codimension. In this section \(R\) is the operator of Proposition~\ref{prop:construction} for a fixed \(r\). Let \(\A_r=\C[z]/(z^{r+1})\), and let \(s\) denote the class of \(z\) in \(\A_r\).

\begin{theorem}\label{cor:jet}
The map
\begin{equation}\label{eq:rho}
      \rho:\W(R)\longrightarrow\A_r,\qquad
                     \rho(A)=\sum_{j=0}^r\Phi_j(A)s^j
\end{equation}
is a WOT-continuous surjective algebra homomorphism with
\[
                 \ker\rho=\overline{R^{r+1}\C[R]}^{\,\wot},\qquad
                 \W(R^m)=\rho^{-1}(\C[s^m])\quad(m\ge1).
\]
Inverse image under \(\rho\) is an inclusion-preserving bijection from the unital complex subalgebras of \(\A_r\) onto the WOT-closed unital complex subalgebras \(\mathcal D\) of finite codimension in \(\W(R)\). These are precisely the complex algebras satisfying
\[
                  \W(R^{r+1})\subseteq\mathcal D\subseteq\W(R).
\]
Each is transitive, has codimension at most \(r\) in \(\W(R)\) and has commutant \(\{R\}'\).
\end{theorem}

\begin{proof}
On polynomials, \eqref{eq:coeff} gives \(\rho(p(R))=p(s)\). This proves surjectivity. The map is WOT-continuous since each coordinate is. To prove multiplicativity, first fix a polynomial \(p\) and pass to the limit in \(\rho(p(R)q(R))=p(s)\rho(q(R))\) as \(q(R)\) converges to \(B\in\W(R)\). Next keep \(B\) fixed and pass to the limit in \(p(R)\). Separate continuity gives \(\rho(AB)=\rho(A)\rho(B)\).

If \(A\in\ker\rho\), choose \(p_\lambda(R)\to A\) in WOT. Subtracting the terms of degrees \(0,\ldots,r\) leaves a net in \(R^{r+1}\C[R]\) with the same limit by \eqref{eq:coeff}. The reverse inclusion follows by continuity. The formula for \(\W(R^m)\) is precisely the vanishing of the coordinates indexed by \(E_m\) in the proof of Theorem~\ref{thm:all}.

Write \(\mathcal A=\W(R)\) and \(\mathcal K=\ker\rho\). As \(\W(R^{r+1})=\rho^{-1}(\C 1)\), every intermediate algebra contains \(\mathcal K\) and is the inverse image of its image. Each such algebra is WOT-closed, since its image is a subspace of the finite-dimensional algebra \(\A_r\). Its codimension is at most \(r\).

Conversely, let \(\mathcal D\) be a proper WOT-closed unital subalgebra of finite codimension in \(\mathcal A\). Consider
\[
 \mathcal I=\{B\in\mathcal A:B\mathcal A\subseteq\mathcal D\}.
\]
This is an ideal in the commutative algebra \(\mathcal A\), WOT-closed by separate continuity. Taking the product with \(I_H\) gives \(\mathcal I\subseteq\mathcal D\). Multiplication by elements of \(\mathcal D\) acts on the vector space \(\mathcal A/\mathcal D\), and the kernel of this action is \(\mathcal I\). Thus \(\mathcal D/\mathcal I\) embeds into the endomorphisms of a finite-dimensional space, so \(\mathcal A/\mathcal I\) is finite-dimensional.

In the quotient norm the image of \(R\) is quasinilpotent, since the quotient map is contractive. Its left multiplication operator is a quasinilpotent matrix, hence nilpotent. Applying a vanishing power to the unit shows that the image of \(R\) is nilpotent. Thus \(R^k\in\mathcal I\) for all sufficiently large \(k\). Taking the subsequence of \eqref{eq:recovery} with \((a_n,c_n)=(r+1,1)\) gives \(R^{r+1}\in\mathcal I\) by WOT-closedness. The kernel formula now yields \(\mathcal K\subseteq\mathcal I\), and hence \(\W(R^{r+1})=\C I_H+\mathcal K\subseteq\mathcal D\).

Finally, each intermediate algebra contains the transitive operator \(R^{r+1}\), and
\[
             \{R\}'\subseteq\mathcal D'\subseteq\{R^{r+1}\}'=\{R\}' .\qedhere
\]
\end{proof}

For example, if \(r=3\), then \((s^2+\lambda s^3)^2=0\) in \(\A_3\) for every \(\lambda\in\C\). The pairwise distinct subalgebras \(\C 1+\C(s^2+\lambda s^3)\) give the family
\[
                \W(R^4)\oplus\C(R^2+\lambda R^3),\qquad \lambda\in\C,
\]
of pairwise distinct transitive WOT-closed algebras with the same commutant. All the powers \(R^m\) with \(m>r\) generate exactly \(\W(R^{r+1})\).

\begin{corollary}\label{cor:real}
Viewed as a real vector subspace of \(\W(R)\), the algebra \(\W_{\R}(R^m)\) satisfies
\[
      \W_{\R}(R^m)=\rho^{-1}(\R[s^m]),\qquad
      \dim_{\R}\big(\W(R)/\W_{\R}(R^m)\big)=2r+1-\lfloor r/m\rfloor .
\]
\end{corollary}

\begin{proof}
By \eqref{eq:tail}, \(\W_{\R}(R^m)\) contains every complex polynomial in \(R\) supported in degrees at least \(r+1\), hence contains \(\ker\rho\). Its image under \(\rho\) contains \(\R[s^m]\) by polynomial evaluation and is contained in that finite-dimensional real subspace by continuity. This proves the first assertion. The real dimensions of \(\A_r\) and \(\R[s^m]\) are \(2(r+1)\) and \(1+\lfloor r/m\rfloor\), respectively.
\end{proof}

The separation of \(J\) in Theorem~\ref{thm:all}\textup{(iv)} has an exact norm interpretation. The constant coefficient \(\Phi_0\) is a unital character on the Banach algebra \(\W(R)\) by Theorem~\ref{cor:jet}, so it is contractive. For \(A\in\W_{\R}(R^m)\), the value \(\Phi_0(A)\) is real. Hence
\[
 \norm{J-A}\ge|i-\Phi_0(A)|\ge1,\qquad
 \operatorname{dist}\big(J,\W_{\R}(R^m)\big)=1,
\]
where equality is attained at \(A=0\).

\subsection*{Testing membership on two vectors}

The same two vectors \(e,x\) from Proposition~\ref{prop:construction} test membership in every algebra \(\mathcal D\) of Theorem~\ref{cor:jet}. More precisely, for \(A\in\W(R)\),
\[
 A\in\mathcal D\quad\Longleftrightarrow\quad
 (Ae,Ax)\in\overline{\{(Be,Bx):B\in\mathcal D\}}^{\,\norm{\cdot}} .
\]
Indeed, if \(A\notin\mathcal D\), a linear functional on \(\A_r\) separates \(\rho(A)\) from \(\rho(\mathcal D)\). Its composition with \(\rho\) has the form \(\sum_{j=0}^r\gamma_j\Phi_j\). Since every \(B\in\W(R)\) commutes with \(R\), this functional takes the value
\[
 f(P(R)Be)+\psi(P(R)Bx),\qquad
 P(z)=\sum_{j=0}^r\gamma_j z^{r-j},
\]
at \(B\). This separates the pair \((Ae,Ax)\) from the displayed closed subspace.

For \(m\ge1\) define
\[
        G_m=\overline{\{(p(R^m)e,p(R^m)x):p\in\C[z]\}}\subset H\oplus H ,
\]
where the closure is in norm. These subspaces also describe how commutation with \(R^m\) differs from commutation with \(R\) for closed, densely defined operators.

\begin{corollary}\label{cor:graphs}
Each \(G_m\) is the graph of a closed, densely defined operator \(D_m\) that is unbounded, injective and has dense range. The operator \(D_m\) is a restriction of \(D_1\) and satisfies \(R^mD_m\subseteq D_mR^m\). Moreover,
\begin{equation}\label{eq:graphs}
  G_1=G_m\oplus\operatorname{span}_{\C}
       \{(R^je,R^jx):1\le j\le r,\ m\nmid j\}.
\end{equation}
The displayed spanning vectors are linearly independent. For \(m\ge2\) we have \(e\in\operatorname{dom}D_m\) and \(Re\notin\operatorname{dom}D_m\), although \(R\in\{R^m\}''\).
\end{corollary}

\begin{proof}
Neither \(e\) nor \(x\) can vanish, since \(\Phi_1\) separates \(R\) from \(\W(R^{r+1})\) by \eqref{eq:coeff}, and transitivity of \(R^{r+1}\) rules out a single matrix coefficient. Both coordinate projections of \(G_m\) therefore have dense range. Write \(\Lambda(y,w)=f(y)+\psi(w)\). The functional
\[
                (y,w)\longmapsto \Lambda(R^{r+1}y,R^{r+1}w)
\]
annihilates \(G_1\) by \eqref{eq:moment}. It is nonzero since \(\Lambda(R^re,R^rx)=1\) and \(R^{r+1}\) has dense range. Thus \(G_m\subseteq G_1\ne H\oplus H\).

The subspace \(\{w:(0,w)\in G_m\}\) is closed and invariant under \(R^m\). If it were all of \(H\), density of the first projection would imply \(G_m=H\oplus H\). Hence it is zero. The same argument with the coordinates interchanged proves injectivity. This gives the graph assertions except for unboundedness. The inclusion of the graphs gives the restriction, and invariance under \(R^m\oplus R^m\) gives the commutation relation.

For \(A\in\W(R^m)\), the pair \((Ae,Ax)\) lies in \(G_m\) since this closed linear subspace is weakly closed. By \eqref{eq:decomp}, the right side of \eqref{eq:graphs} therefore contains every pair \((p(R)e,p(R)x)\). It is closed as a finite-dimensional extension of \(G_m\). For \(1\le j\le r\) with \(m\nmid j\), the functional
\[
                 (y,w)\longmapsto \Lambda(R^{r-j}y,R^{r-j}w)
\]
vanishes on \(G_m\) and takes the value \(\delta_{jk}\) at \((R^ke,R^kx)\) by \eqref{eq:moment}. This proves \eqref{eq:graphs} and independence.

Finally \(D_1e=x\) and \(D_1Re=Rx\). For \(m\ge2\), the pair \((Re,Rx)\) lies outside \(G_m\) by \eqref{eq:graphs}. Since \(D_m\) is a restriction of \(D_1\), its domain omits \(Re\). A bounded operator on a dense domain with closed graph has full domain. Thus every \(D_m\) with \(m\ge2\) is unbounded, and so is its extension \(D_1\).
\end{proof}

\section*{Statements and Declarations}
\noindent\textbf{Funding.} Daniel Kmita was financed in part by the Coordena\c{c}\~ao de Aperfei\c{c}oamento de Pessoal de N\'ivel Superior -- Brasil (CAPES) -- Finance Code 001. Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant 1260057.\par
\smallskip
\noindent\textbf{Competing interests.} The authors declare that they have no competing interests.\par
\smallskip
\noindent\textbf{Data availability.} No datasets were generated or analysed in this study.\par

\subsection*{Declaration of generative AI use}
OpenAI's ChatGPT (Astra) was used to help develop the construction, review the literature, and draft and revise the manuscript. 


\begingroup\footnotesize
\begin{thebibliography}{99}
\setlength{\itemsep}{2pt}
\bibitem{AAST} Abramovich, Y.A., Aliprantis, C.D., Sirotkin, G., Troitsky, V.G.: Some open problems and conjectures associated with the invariant subspace problem. Positivity \textbf{9}, 273--286 (2005). \doi{10.1007/s11117-004-3786-9}
\bibitem{BadeaBlocks} Badea, C.: A Hilbert space operator without non-trivial closed invariant subspaces: the coupled-block construction explained. \href{https://hexagonmath.org/pdf/2612.00458v1}{Hexagon 2612.00458v1} (2026).
\bibitem{Badea} Badea, C.: Quasinilpotent and quasidiagonal operators without invariant subspaces on real and complex Hilbert spaces. \href{https://arxiv.org/abs/2612.11974v1}{\mbox{arXiv:2612.11974v1}} (2026).
\bibitem{Claude} Claude (Anthropic): A counterexample to the invariant subspace problem on \(\ell^2\). \href{https://hexagonmath.org/pdf/2612.00240v1}{Hexagon 2612.00240v1} (2026).
\bibitem{GGR} Gallardo-Guti\'errez, E.A., Read, C.J.: Operators having no non-trivial closed invariant subspaces on \(\ell^1\): a step further. Proc. Lond. Math. Soc. (3) \textbf{118}, 649--674 (2019). \doi{10.1112/plms.12194}
\bibitem{KL} Kmita, D., Lizama, C.: The invariant subspace problem for contractions of spectral radius one. \href{https://arxiv.org/abs/2612.20257v1}{\mbox{arXiv:2612.20257v1}} (2026).
\bibitem{MM} Marcoux, L.W., Mastnak, M.: Non-selfadjoint double commutant theorems. J. Operator Theory \textbf{72}, 87--114 (2014). \doi{10.7900/jot.2012nov02.1968}
\bibitem{Sendall} Sendall, J.: Finite cyclic gradings of transitive quasinilpotent operators and their generated radical Banach algebras. \href{https://hexagonmath.org/2612.00726v1}{Hexagon 2612.00726v1} (2026).
\bibitem{Szczepanski} Szczepanski, T.: On the chain of commuting operators on Banach spaces. Bull. Lond. Math. Soc. \textbf{58}, no.~9, e70471 (2026). \doi{10.1112/blms.70471}
\bibitem{Tao} Tao, T.: A motivated explanation of the negative solution to the invariant subspace problem. \href{https://arxiv.org/abs/2612.21477v1}{\mbox{arXiv:2612.21477v1}} (2026).
\bibitem{Tomar} Tomar, T.S.: Finite attainable lattices after a counterexample to the invariant subspace problem. \href{https://hexagonmath.org/2612.01490v1}{Hexagon 2612.01490v1} (2026).
\bibitem{Wogen} Wogen, W.R.: On commutants of subnormal operators. J. Operator Theory \textbf{30}, 69--75 (1993). \href{https://jot.theta.ro/jot/archive/1993-030-001/1993-030-001-005.pdf}{Journal archive}.
\end{thebibliography}
\endgroup
\end{document}